\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{tikz}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=152mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 83 — Binary Necklaces with Identical Local Counts and Factorization Lengths but Widely Different Catenary Degrees},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\Zf}{\mathsf Z}
\newcommand{\kap}{\mathsf c}
\newcommand{\tv}{\operatorname{TV}}
\newcommand{\meet}{\mathbin{\wedge}}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\B}{\mathcal B}
\numberwithin{equation}{section}
\title[Binary necklaces and catenary degrees]{CGI 83 --- Binary Necklaces with Identical Local\\
Counts and Factorization Lengths but Widely\\
Different Catenary Degrees}
\author{Rui Hao}\date{}
\begin{document}
\begin{abstract}
We construct pairs of binary necklaces of length $N$ with identical
cyclic substring counts up to a positive fraction of $N$ and with the
same number of factorizations at every length under the least cyclic
shuffle. One catenary degree is any prescribed integer at least four.
The other grows linearly in $N$. Deleting the unique shortest
factorization on each side leaves a length-preserving isometry.
For independent uniform samples of factorizations observed through
lengths and mutual distances, we compute the exact total variation
distance. If each necklace has $M$ factorizations and the sample size
is asymptotic to $cM$, this distance tends to $1-e^{-c}$.
The number $M$ is exponential in $N$. The minimax number
of draws for error at most $1/3$ under each alternative is
$(\log(3/2)+o(1))M$.
\end{abstract}
\maketitle
\begin{center}
\small This is the eighty-third paper in the series \emph{Complex Geometry of Integers}.
\end{center}

\section{Two kinds of information about a necklace}

\subsection*{Two necklaces of 80 beads}
Each necklace has $48$ beads labelled $a$ and $32$ labelled $z$.
Every word of length at most eight occurs equally often at cyclic
positions in the two necklaces. Nine consecutive $a$'s occur eight
times in $X$ and nine times in $Y$. Both necklaces have eleven
factorizations into atoms under the least cyclic shuffle. The lengths
$7,9,11,13$ occur with multiplicities $1,4,5,1$, respectively.

To change one factorization into another, cancel their common atoms
with multiplicity and count the larger of the two remaining multisets.
This is the cost of a direct step. In $X$ every step out of the
unique shortest factorization costs eight. In $Y$ the direct step
from the shortest to the longest costs ten, yet three successive
steps of cost four suffice. The least step bound that connects
all factorizations, the catenary degree, is eight in $X$ and four in $Y$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.47cm,y=.475cm,font=\footnotesize]
\foreach \shiftx/\name/\cost in {0/X/8,5/Y/4}{
\begin{scope}[xshift=\shiftx*1.47cm]
\node at (1.5,3.8) {$\name$};
\foreach \x/\length in {0/7,1/9,2/11,3/13}
 \node at (\x,2.88) {$\length$};
\draw[thick,marine] (0,0)--(1,0)--(2,0)--(3,0);
\draw[marine] (1,-2)--(1,1) (2,-2)--(2,2);
\foreach \x/\weight in {0.5/\cost,1.5/4,2.5/4}
 \node[above] at (\x,0) {$\weight$};
\foreach \y in {-2,-1,0,1} \fill[marine] (1,\y) circle (2.1pt);
\foreach \y in {-2,-1,0,1,2} \fill[marine] (2,\y) circle (2.1pt);
\fill[marine] (3,0) circle (2.1pt);
\fill[marine] (-.09,0)--(0,.28)--(.09,0)--(0,-.28)--cycle;
\end{scope}}
\end{tikzpicture}
\caption{Spanning trees for the two examples. Columns give factorization
lengths. Vertical steps cost two. The horizontal labels give the other
step costs. At each threshold the retained tree edges give the same
components as the full distance graph.}
\label{fig:pair}
\end{figure}

\subsection*{Definitions}
A necklace is a word up to rotation. We retain the orientation and
the full length, even for a power. Use the binary alphabet $a<z$.
A cyclic shuffle of two necklaces is an interleaving that preserves
the cyclic order within each input. Represent each necklace by its
lexicographically least rotation. The \emph{least cyclic shuffle}
$X\odot Y$ is the necklace with least representative among the cyclic
shuffles. This gives a commutative cancellative monoid, as recalled
in Section~\ref{sec:coordinates}.

An atom is a nonempty necklace that cannot be written as a product
of two nonempty necklaces. Write $\Zf(W)$ for the set of unordered
factorizations of $W$ into atoms. A factorization $F$ is a multiset,
with size $|F|$ counting multiplicity. Put
\[
 \Phi_W(T)=\sum_{F\in\Zf(W)}T^{|F|},\qquad
 d(F,G)=\max(|F|,|G|)-|F\meet G|,
\]
where the intersection takes minimum multiplicities. The catenary
degree $\kap(W)$ is the least $b$ for which the graph on $\Zf(W)$
joining pairs at distance at most $b$ is connected.
Also let $C_j(W)$ record the number of occurrences of every binary
word of length $j$ at cyclic starting positions of $W$. These windows
are taken in the product itself.

\begin{theorem}\label{th:main}
Fix an integer $p\ge2$ and a real $\beta>0$. For all sufficiently
large integers $n$ there are binary necklaces $X,Y$ of equal length
$N$ with the following properties. Put $u=pn+2$.
\begin{enumerate}
\item $C_j(X)=C_j(Y)$ for $1\le j\le u$, and $C_{u+1}(X)\ne C_{u+1}(Y)$.
\item $\Phi_X=\Phi_Y$. There is a length-preserving bijection of
factorizations which preserves all distances after deletion of the
unique shortest factorization on each side.
\item $\kap(X)=u$ and $\kap(Y)=p+2$.
\item With $M=\Phi_X(1)$,
\[
       N=(8p+2+5\beta+o(1))n,\qquad
       \log_2 M=(\beta+o(1))n .
\]
\end{enumerate}
\end{theorem}

For $p=2,\ \beta=1$, the local counts agree through $(2/23+o(1))N$
and the two degrees are $2n+2$ and $4$. A window of length $N$
always identifies the necklace, and no catenary degree can exceed
$N$. Thus both the window length and the degree gap have the largest
possible order of growth.

Suppose an observer knows the two candidates. From an unknown one
draw $s$ independent uniform factorizations with replacement. Reveal
their lengths in order and the matrix of all their pairwise distances.
Write $P_X^s,P_Y^s$ for the resulting laws.
\begin{theorem}\label{th:test}
For the pairs in Theorem~\ref{th:main}, if $s/M\to c\in[0,\infty]$, then
\[
                 \tv(P_X^s,P_Y^s)\ \longrightarrow\ 1-e^{-c}.
\]
The limit is unchanged if the sizes of all nonempty subfamily
intersections are also revealed. For randomized decisions the least number of draws for success
probability at least $2/3$ under each alternative is
$(\log(3/2)+o(1))M$.
\end{theorem}

Section~\ref{sec:test} gives the finite formula and its proof.
The sampling restriction matters. A query for the shortest point
and a point in the next length class would settle the question with
one distance.

\subsection*{Loops in the Complex Geometry of Integers series}
Choose positive based meridians about $0$ and $1$ in
$\mathbb C\setminus\mathbb Z[i]$ whose images freely generate the
fundamental group after the other punctures are filled in. Read $a$
and $z$ as these two meridians. Changing the starting letter conjugates
the loop word. The opening pair has identical winding numbers $(48,32)$
about the two points. Its two positive words are cyclically reduced
and are not rotations of one another, since their counts of $a^9$
differ. They are nonconjugate in the free group on the two meridians,
so the original loops cannot be freely homotopic. The catenary degree
refers to the shuffle operation on the chosen words. It imposes no
metric on homotopies.

\subsection*{Related problems}
The ambiguity of contiguous substring counts is central to sequence
reconstruction, for example in the discussion of repeats in
\cite{BBT}. Cyclic shuffles have been studied for permutation
statistics \cite{cyclic}. Here repeated letters and selection of
a single least shuffle are essential. Catenary degrees measure
the sizes of relations between factorizations \cite{FG}. Our question
concerns two elements of one fixed binary monoid with prescribed
agreement of local counts and of all length multiplicities. The
construction puts the difference in the connectivity threshold at
one point of an exponentially large set.

\section{Coordinates and the pair of words}\label{sec:coordinates}

Paper~\cite{CGI80}, Lemma~2.1 and Proposition~2.2, gives the
Lyndon coordinates and the binary atom criterion for this product.
That paper studies the lengths of factorizations of one necklace
and local reports on its atoms. We compare two products and count
windows directly in each product. We recall the coordinate argument
and prove the admissibility tests for our specific blocks below.

Reverse the alphabet order, keeping a proper prefix smaller than the
word. A Lyndon word in this order is strictly smaller than each
nonempty proper suffix. Take the unique nonincreasing Lyndon
factorization of the least rotation of $W$. Its multiset of factors
is denoted by $v(W)$. A multiset occurs exactly when its nonincreasing
concatenation is a least rotation in the \emph{original} order.

\begin{lemma}\label{le:shuffle}
The map $v$ is injective and $v(X\odot Y)=v(X)+v(Y)$.
\end{lemma}
\begin{proof}
The concatenation recovers the representative. In a cut of a cyclic
shuffle, the positions of either input spell a rotation of that input.
Putting its least rotation in these positions can only decrease the
word. Thus it suffices to minimize among linear shuffles of the two
representatives. This is maximization for the reversed alphabet since
the lengths are equal. Even if all Lyndon factors of both words may
be shuffled independently, the greatest possible word is their
nonincreasing concatenation by the leading term theorem
\cite[Section~4]{MR}. Merging the two ordered lists attains that word
with the required input orders.
\end{proof}

Consequently the operation is associative, commutative and cancellative.
The number of letters is positive on nonempty factors and additive,
so every element has a finite nonempty set of factorizations. For
$F\ne G$ in one such set we have
\begin{equation}\label{eq:dist}
              d(F,G)\ge 2+\big||F|-|G|\big|.
\end{equation}
Indeed, cancel the common atoms. Neither side can be empty and a
single atom cannot equal a product of two or more atoms.

\subsection*{The ordinary blocks}
Take $n\ge3$, $1\le m<n$ and $d_0=\lceil\log_2 n\rceil$.
Use $k=n-m$ copies of the short block $S=za^p$ and $m$ distinct
long blocks
\begin{equation}\label{eq:long}
 L_i=z^3a^{p-1}za\prod_{\nu=1}^{d_0}(z^{1+\epsilon_\nu(i)}a),
                   \qquad 0\le i<m,
\end{equation}
where the $\epsilon_\nu(i)$ are the $d_0$ binary digits of $i$,
most significant first. Denote this multiset of $n$ blocks by $\B$
and its nonincreasing concatenation in the reversed alphabet by $U$.
The blocks are Lyndon since their initial $z$-run is uniquely longest.
Distinct blocks are prefix-incomparable, so the concatenation is
also in increasing order for $a<z$. In particular the short blocks
come first.

\subsection*{The two special blocks}
Write $u=pn+2$, $r=u+1$. Define
\begin{equation}\label{eq:pair}
\begin{aligned}
 G_X&=z^{u-1}a^{r-1}za^r U,&
 X&=[a^{pn+r} U G_X z^u],\\
 G_Y&=z^u a^{r-2}za^r U,&
 Y&=[a^{pn+r+1} U G_Y z^{u-1}].
\end{aligned}
\end{equation}
Brackets take the rotation class. The initial $a$-run is uniquely
longest in each representative, and the two runs differ in length.
The $G$ blocks are Lyndon by the same initial-run test. The displayed
splittings into single letters, ordinary blocks in the first $U$,
one special block and final single letters give exactly the Lyndon
coordinates. In particular the copy of $U$ \emph{inside} $G$ is
never split into available coordinates.

For the opening pair set $n=3$, $p=2$ and $m=1$. Then
$U=(za^2)^2z^3azazaza$, and \eqref{eq:pair} becomes
\[
 X=[a^{15}U z^7a^8 za^9 U z^8],\qquad
 Y=[a^{16}U z^8a^7 za^9 U z^7].
\]
Both necklaces have length $80$. Sections~3 and~4 give their step
costs and multiplicities. The ancillary program also enumerates the
two full distance matrices and verifies Figure~\ref{fig:pair}.

\begin{lemma}\label{le:windows}
The counts $C_j$ agree through $j=u$ and differ at $j=u+1$.
\end{lemma}
\begin{proof}
Four runs change length by one, two of each letter, and the shorter
version of every changed run has length at least $u-1$.
For windows of size $j\le u$, lengthening a run of length at least
$j-1$ adds just the constant window on that letter. Indeed,
nonconstant windows cannot contain the run and positions on both
sides, and those touching one boundary keep the same prefixes or
suffixes. The changes cancel by letter. At size $u+1$ the initial
$a$-run contributes one more constant window in $Y$ and the shortened
$a$-run in $G_Y$ had length only $u$ in $G_X$.
\end{proof}

\section{The factorization spaces}

For a submultiset $E$ of $\B$ let $U_E$ denote its ordered
concatenation. A divisor involving nonsingleton coordinates has to
pass the least-rotation test in the form
\[
             a^h U_E z^q\quad\text{or}\quad a^h U_E G z^q
\]
with $G$ the relevant special block. In the first case $E\ne\varnothing$.
We call $(h,q)$ its pair of single-letter counts.

\begin{lemma}\label{le:pairs}
For ordinary blocks alone the admissible pairs are precisely
$h\ge p,\ q\ge1$. In the presence of $G=z^b a^w za^r U$ they are
\[
  h\ge r+1,\ q\ge1,\qquad\text{or}\qquad
  h=r,\quad E=\B,\quad q\ge b+1 .
\]
\end{lemma}
\begin{proof}
We need $h\ge1$ to start with $a$ and $q\ge1$ to prevent the final
$a$-run from joining the initial one. In the ordinary case a short
block forces $h\ge p$. With only long blocks, $h\ge p-1$ is necessary
and equality fails because the internal $a^{p-1}za$ beats the initial
$a^{p-1}zz$. The pair $(p,1)$ works. If there are no short blocks
the initial run is uniquely longest. If all are short the word is a
power of $a^p z$. Otherwise, among the starts at runs of $p$ letters
$a$, the first has the most repetitions of $a^p z$ before a long
block introduces a second consecutive $z$. It gives the least rotation.
Larger pairs work by adding single-letter factors in Lemma~\ref{le:shuffle}.

For the second case $h\ge r$ is forced and $h>r$ suffices.
At $h=r$ the only rival is the internal $a^r U$. If $E$ is proper,
then $U$ followed by $z^q$ wins against $U_E$ followed by $z^b a^w$.
At a first differing block the omitted block comes earlier in the
original order. If $U_E$ is a proper initial list, the next ordinary
block begins with at most three letters $z$, fewer than $b$.
For $E=\B$ the two starts agree through $a^r U$.
Compare $z^b a^w z$ with $z^q a^r$. At $q=b$ the latter wins since
$w<r$. The initial start wins exactly for $q>b$.
\end{proof}

The minimal pairs $(p,1)$ and $(r+1,1)$ give atoms. With $q=1$
one cannot use two factors containing nonsingleton coordinates,
and minimality prevents removal of single letters. The additional
pair $(r,b+1)$ for $E=\B$ gives an atom as well. Its special block
already requires at least $r$ copies of $a$. Every nonminimal pair
admits removal of a single letter. The other atoms are $[a]$ and
$[z]$. This exhausts the possibilities by Lemma~\ref{le:shuffle}.

\subsection*{A common index set}
Partition the multiset consisting of $\B$ and one distinguished
symbol into nonempty groups. Equal short blocks are indistinguishable,
and groups are unordered. Mark the group containing the symbol.
Let $t$ be the number of unmarked groups, so $0\le t\le n$.
The marked group uses $G$ and its assigned ordinary blocks with
pair $(r+1,1)$, and each other group uses pair $(p,1)$.
Supply all remaining single letters as atoms. Their counts are
\begin{equation}\label{eq:budget}
\begin{array}{c|cc|c}
 & [a]&[z]&\text{length}\\ \hline
 X& p(n-t)-1 &u-1-t & 2pn+1-pt\\
 Y& p(n-t)   &u-2-t & 2pn+1-pt .
\end{array}
\end{equation}
For $Y$ these are all the factorizations since $b+1=u+1$ exceeds
the available $u-1$. For $X$ they give precisely the ordinary
factorizations, indexed by $t<n$. Its remaining factorization is
\[
             F_*=[a^r U G_X z^u]+pn[a].
\]
Here addition denotes multiset union. This uses all $u$ single
letters $z$, with $b+1=u$. The missing partition at $t=n$ has all
groups of size one and is unique. Its length on the $Y$ side is
$pn+1$, exactly $|F_*|$. This proves equality of the polynomials.

The bijection on $t<n$ relabels the marked atoms injectively and
changes both single-letter counts by constants of opposite sign.
Therefore the size of the intersection of \emph{any} nonempty
family of these points is preserved, as are lengths and distances.

\subsection*{Connectivity at every threshold}
A merger of two groups, at most one marked, produces one group
and releases $p$ copies of $[a]$ and one $[z]$. Its distance is
$p+2$. Thus the ordinary points are connected at that threshold,
by successive mergers to $t=0$. By \eqref{eq:dist} no smaller step
can change the length. On the $X$ side the only atoms common to
$F_*$ and an ordinary factorization in class $t$ are the
$p(n-t)-1$ copies of $[a]$. Consequently
\begin{equation}\label{eq:star}
             d_X(F_*,F)=2pn+1-pt-(p(n-t)-1)=u.
\end{equation}
This proves the degree assertions.

Within each ordinary length class, steps of size two suffice.
To see this, order the ordinary blocks in a fixed list. Make the first
$t$ entries singleton groups, one at a time. If the next entry is in
a remaining unmarked group, transfer its companions to the marked group.
If it is in the marked group, exchange it for the contents of one
remaining unmarked group. These changes involve at most two atoms.
The final partition depends only on $t$. Thus below threshold two
all points are isolated. From two up to but excluding $p+2$, the
components are the length classes on both sides. From $p+2$ to
$u-1$ only $F_*$ is separated from the other points of $X$, while
$Y$ is connected.

\section{Counting the common length classes}

Write $A_t$ for the number of partitions above with $t$ unmarked
groups and $\left\{\begin{smallmatrix}l\\b\end{smallmatrix}\right\}$
for a Stirling number of the second kind. Then
\begin{align}
 \Phi_X(T)=\Phi_Y(T)&=\sum_{t=0}^n A_t T^{2pn+1-pt},\notag\\
 A_t&=[x^k y^t]\prod_{i=1}^k(1-yx^i)^{-1}
  \sum_{b=1}^{m+1}
  \left\{\begin{matrix}m+1\\ b\end{matrix}\right\}
  \frac{y^{b-1}}{(1-x)^b}.                                    \label{eq:coeff}
\end{align}
First partition the $m$ long blocks and the distinguished symbol into
$b$ groups. Allocate any number of short blocks to each of these
now distinguishable groups. The remaining groups of short blocks
alone are given by an integer partition.

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Choose $m=\lfloor\beta n/d_0\rfloor$. Let $P(v)$ and $B_j$ be the
integer partition and Bell numbers, with $P(0)=1$. We have
\begin{equation}\label{eq:Bell}
 B_{m+1}\le M\le B_{m+1}\binom{n}{m}\sum_{v=0}^k P(v).
\end{equation}
For the lower bound put all short blocks in the marked group.
For the upper bound use $\binom{k-v+b-1}{b-1}\le\binom n m$ for
each allocation after fixing the $v$ short blocks in pure groups.
The two extra factors above are $2^{o(n)}$. Indeed,
$\binom n m\le(en/m)^m$, and a partition of $v$ is specified by
the multiplicities of parts up to $\sqrt v$ and a list of at most
$\sqrt v$ larger parts. This gives $\log P(v)=O(\sqrt v\log(v+2))$.
Also $B_j\le j^j$, while fixing $\lfloor j/\log j\rfloor$ specified
objects in separate groups and assigning the rest to those groups
gives $\log B_j\sim j\log j$. Hence $\log_2 M\sim\beta n$.

Let $w(i)$ count the one bits of $i$. We have
\[
 |U|=(p+1)n+3m+2md_0+\sum_{i<m}w(i),\qquad
 N=6pn+12+2|U|.
\]
In the lowest $\lfloor\log_2 m\rfloor$ positions the error from
$m/2$ ones per position sums to $O(m)$ by periodicity. The
remaining positions contribute $O(m)$. This gives
$\sum_{i<m}w(i)=\tfrac12m\log_2 m+O(m)$ and the stated value of $N$.
\end{proof}

With letter weights $1$ for $a$ and $4$ for $z$, the common total
weight is
\[
 H=12pn+24+2\wt(U)=(14p+8+14\beta+o(1))n.
\]
Indeed each long block replaces a short one at extra cost
$12+5d_0+4w(i)$. In a larger ordered alphabet all factorizations
are unchanged since the product preserves letter counts.

\section{How many random factorizations suffice?}\label{sec:test}

For a partition $\pi$ let $\sigma(\pi)$ be its number of singleton
groups, including the marked group if it consists of the distinguished
symbol alone. Let
\[
 D=M-1-\#\{\pi:t(\pi)<n,\quad pt(\pi)+\sigma(\pi)=n-1\}.
\]
We use total variation in the convention $\tv(P,Q)=\sup_A|P(A)-Q(A)|$.

\begin{proposition}\label{prop:tv}
For every integer $s\ge1$,
\begin{equation}\label{eq:tv}
 \tv(P_X^s,P_Y^s)
  =1-\left(1-\frac1M\right)^s-\left(1-\frac DM\right)^s
       +\left(1-\frac{D+1}M\right)^s .
\end{equation}
\end{proposition}
\begin{proof}
In $Y$ the shortest factorization has $(p-1)n$ copies of $[z]$,
no $[a]$, and all the singleton groups. Its distance to the point
indexed by $\pi$ with $t<n$ is therefore
\begin{equation}\label{eq:yd}
       2pn+1-pt-(p-1)n-\sigma(\pi)=(p+1)n+1-pt-\sigma(\pi).
\end{equation}
This equals $u$ precisely for the points subtracted above. Thus $D$
counts the ordinary points whose distances to the shortest point
differ between the two spaces.

Use the same sequence of random partitions on both sides.
The observations agree unless the shortest point and at least one
of those $D$ points are both drawn. The probability of this event
is the right side of \eqref{eq:tv} by inclusion-exclusion, giving an
upper bound. Conversely the observable event that a shortest point
and a longer point have distance different from $u$ has exactly
this probability in $Y$ and probability zero in $X$.
\end{proof}

\begin{lemma}\label{le:typical}
For a uniform partition in the common index set, $t/n\to0$ in
probability. In particular $D/M\to1$.
\end{lemma}
\begin{proof}
Condition first on the partition of the $m+1$ distinguishable objects
in \eqref{eq:coeff}. The probability that it has $b\le n^{2/3}$
groups tends to zero. Indeed there are at most
$n^{(2/3)(m+1)}$ such partitions by assigning labels to groups,
each with at most $2^{o(n)}$ completions by \eqref{eq:Bell}.
Their logarithm to base two is at most $(2\beta/3+o(1))n$.

Fix $\eta>0$ and a remaining partition with $b>n^{2/3}$.
Since $b\le m+1=o(n)$, the event $t\ge\eta n$ requires at least
$\eta n/2$ short blocks in pure groups for large $n$.
The number of completions with $v$ such blocks relative to the
number with zero is
\[
 P(v)\frac{\binom{k-v+b-1}{b-1}}{\binom{k+b-1}{b-1}}
   =P(v)\prod_{i=0}^{v-1}\frac{k-i}{k+b-1-i}
   \le P(v)\exp\left(-\frac{v(b-1)}{k+b-1}\right).
\]
Summing over $v\ge\eta n/2$ gives $o(1)$ uniformly since
$\log P(v)=O(\sqrt n\log n)$ and $k+b-1\le n$.
This proves the first assertion. As $\sigma\le t+1$, the exceptional
equality $pt+\sigma=n-1$ has probability tending to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:test}]
The formula in Proposition~\ref{prop:tv} and Lemma~\ref{le:typical}
give the limit. For the enriched observations the same coupling
still gives the upper bound $1-(1-1/M)^s$, since every intersection
size on the ordinary points is preserved. The original observations
give a matching lower limit.

For the opening pair $M=11$ and $D=8$. Two draws give total
variation $16/121$ by \eqref{eq:tv}. The asymptotic sample count in
the theorem follows from the more general bound below.
\end{proof}

\begin{corollary}\label{cor:minimax}
For either observation model let $R_s$ be the infimum, over randomized
decisions, of the larger of the two error probabilities. Write $g$
for the number of ordinary points with $(p+1)t<n-2$. Then
\[
 \frac12(1-1/M)^s\le R_s
 \le\frac12\big((1-1/M)^s+(1-g/M)^s\big).
\]
For fixed $0<\varepsilon<1/2$, the least number $s_\varepsilon$ of
draws giving error at most $\varepsilon$ under each alternative satisfies
\[
 s_\varepsilon=\left(\log\frac{1}{2\varepsilon}+o(1)\right)M .
\]
For error $1/3$ the leading constant is $\log(3/2)=0.405465\ldots$,
or approximately $40.55\%$ of $M$ draws asymptotically.
\end{corollary}

\begin{proof}
Under the common sampling of partitions, if no shortest point occurs,
both observation records agree, even with all intersection sizes.
On this event any decision using the same random seed on both sides
errs on exactly one side. Averaging proves the lower bound.

The observed length gives $t$ by \eqref{eq:budget}. Whenever we see
the shortest point and one of the $g$ specified points, their distance
is $u$ in $X$. In $Y$, equation~\eqref{eq:yd} and $\sigma\le t+1$ give
\[
 d_Y\ge(p+1)(n-t)>pn+2=u .
\]
Thus this pair determines the answer without error. Otherwise
toss a fair coin. The probability of missing either required class
is at most the sum of their two miss probabilities, giving the upper
bound. By Lemma~\ref{le:typical}, $g/M\to1$. For $s/M\to c>0$
both bounds tend to $e^{-c}/2$. Taking $s$ just below and above
$M\log(1/(2\varepsilon))$ by any sufficiently small fixed positive
fraction of $M$, and rounding to integers, proves the formula.
\end{proof}

\section*{Reproducibility}
Run \texttt{python3 -B verify.py} in \texttt{anc/} with Python 3.10 or
later. The two programs check 33 finite pairs and reproduce the
80-bead example, including the connectivity thresholds in
Figure~\ref{fig:pair}, the two-draw comparison and the numerical
value of the asymptotic constant. The runner compares the outputs
with the supplied logs. The limit arguments are proved in the text.

\section*{Research direction, AI assistance and human review}
Rui Hao directed this research on local counts and factorization distances in the Complex Geometry of Integers program. He approved the comparison of the two 80-bead necklaces, the sampling result and the interpretation by loops about zero and one.

OpenAI's ChatGPT and Codex assisted with the necklace construction, the mathematical arguments, the minimax estimate, the literature review, proof checks, verification programs, figure and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}